\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Boundary contact of crossing clusters in a critical FK square},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, critical percolation, boundary contact, loop ensembles, crossing estimates}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\diam}{diam}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Boundary contact of crossing clusters\\in a critical FK square}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25133746}}
\begin{document}
\maketitle
\begin{abstract}
In a free square at criticality, how likely is a large FK cluster to approach a side without touching it? For fixed $1\le q<4$, consider a rectangle of width comparable to $H$ running from height $2H$ down to $1\le h\le H/16$ above the side. Allow a horizontal buffer of width $H$ on each end, clear of the corners. Except with probability at most $C(h/H)^c$, every top-to-bottom crossing cluster connects to the side within this enlarged strip. We select a leftmost path for each surviving crossing component of the upper band and test for connections to the side at disjoint scales beside its endpoint. For any subsequential limit of the full loop collection, the estimate lets us distinguish loops touching the boundary from those avoiding it. At $q=3$ we obtain joint convergence of these two classes to the corresponding nested $\mathrm{CLE}_{24/5}$ collections under a coupling hypothesis. It requires geometric control and ordered, exhaustive labels for loop traversals in the square.
\end{abstract}

\section{A simultaneous estimate for crossing clusters}

An open path can approach a free side and then turn back. Even many open connections to the side elsewhere in the same window need not reach the cluster of this path. We ask for a connection for \emph{every} crossing cluster in the window. The distinction matters when the path follows a particular visit of an interface to the side.

Fix $1\le q<4$. On the nearest-neighbor square $G_N=\{0,\ldots,N\}^2$ take the critical Fortuin--Kasteleyn (FK) random-cluster law with free boundary. All edges are random, including the boundary edges. An open edge set $A$ has weight proportional to $q^{k(A)}(\sqrt q)^{|A|}$, where $k$ counts components including isolated vertices. This is the critical parameter $p_c=\sqrt q/(1+\sqrt q)$ \cite[p.~4]{DMT}. We also use the square law with all perimeter edges fixed open. An \emph{actual} path uses open edges of the indicated graph. A boundary identification in the FK weight never supplies a step of a path.

\begin{theorem}[Contact with a straight side]\label{contact}
Fix $0<m<M<\infty$. In lattice units take integers $a,b,h,H$ with
\[
 1\le h\le H/16,\qquad mH\le b-a\le MH.
\]
Let
\[
 T=[a,b]\times[h,2H],\qquad B=[a-H,b+H]\times[0,2H]
\]
denote the induced lattice rectangles. Suppose $B$ lies in the square and meets only its bottom side. For either square law,
\begin{equation}\label{power}
 \Prob\bigl(\text{some vertical crossing cluster of $T$ fails to reach $y=0$ in $B$}\bigr)
 \le C(h/H)^c
\end{equation}
with $C,c>0$ depending only on $q,m,M$. Clusters are components of the actual open graph in $T$ and a vertical crossing cluster meets both terminal rows.
\end{theorem}

Köhler-Schindler and Lehmkuehler \cite[p.~42]{KSL} point out that actual endpoint contact in polygonal domains should follow from a boundary three-arm estimate. Ang, Sun, Yu and Zhuang \cite[\S1.1, footnote~1]{ASYZ} discuss the corresponding issue for the outermost loop surrounding the origin in a wired square. For FK-Ising, Kemppainen and Smirnov \cite[Theorem~3.10, especially (25)]{KS} control related near misses of explored arcs. Here we use rectangle crossings directly under the relevant boundary conditions. This avoids changing the law of a mixed-color arm event from a full box or the plane to a square with a free side.

The exploration adapts the bulk circuit argument of OpenAI \cite[\S15.1, p.~94]{OAI}. We keep its crossing labels, leftmost paths and comparison using actual connectivity along a path. Related uses of crossings at a wall appear in \cite[Lemmas~13.2 and 15.4]{OAI}. To reach a side, we place a sequence of horseshoes about the projection of the path endpoint. Only one leg of each horseshoe extends to the side. This lets us test the connection using edges that the path selection left unexamined.

\section{Proof of Theorem~\ref{contact}}

We use the rectangle case of the crossing theorem of Duminil-Copin, Manolescu and Tassion \cite[Theorem~1.2]{DMT}. In bounded aspect ratios bounded away from zero, the probability of an actual crossing stays away from zero and one, uniformly over all boundary partitions with the edges of the rectangle random. We also use positive association, monotonicity in the boundary wiring and the spatial Markov property \cite[\S2]{DMT}. For any retained edge set, conditioning on the other edges wires its vertices according to their exterior connections, as follows directly by counting components. Fixing edges open improves the lower bounds for increasing events.

\begin{proof}
\emph{Counting the upper crossings.}
Let $U=[a,b]\times[H,2H]$ and let $K$ count its actual vertical crossing components. We first show that $\E K$ is bounded uniformly. Condition for this step on all edges outside $U$. Starting from successive top vertices in a fixed order, explore each as yet undiscovered component completely, testing every incident edge in $U$. At completion the unexplored graph is induced on the remaining vertices. All edges of its cut in $U$ are closed, so any induced wirings involve only the original boundary of $U$.

The remaining law is dominated by the restriction of the law on $U$ with that whole boundary wired. Indeed, even after conditioning the latter on the edges omitted from the remaining graph, the original boundary vertices still present are all wired. Any further actual crossing component requires a crossing in the remaining graph. Its conditional probability is at most the wired crossing probability of $U$, hence at most $1-\eta$ with $\eta>0$. Applying this initially and at completion of each successive crossing gives $\Prob(K\ge j)\le(1-\eta)^j$.

\emph{Selecting a path.}
Now condition on $U$ alone. Give each of its $K$ crossing components a label, with all its vertices on $y=2H$ as sources. Every crossing cluster in $T$ contains such a component, by stopping a descent at its first hit of $H$. For one label look for a simple open path from its sources to $y=h$ in \emph{all} of $T$, allowing returns to $U$. If none exists this label contributes no failure. Otherwise discard horizontal edges at height $h$ for the selection and choose the leftmost path $p$. Its only vertex at height $h$ is its endpoint $(x,h)$.

Here are the selection details. Draw noncrossing spokes from the sources to a common point above $T$ and from the bottom vertices to another below. Enclose the drawing in a disk with just those two points on its boundary, leaving room at the sides for the horizontal buffers. Of the simple augmented open paths, choose one minimizing the area to its left when viewed from bottom to top. A competitor entering the strict left region gives an excursion there between two distinct vertices of the chosen path, possibly including a fan center. Splicing this excursion in path order cuts off a region of positive area on the left. Reversal is allowed and the resulting simple path uses spokes only at its ends. Conversely, a competitor staying in the closed right region can only enlarge the left region, strictly if it differs. Thus the choice is unique and can be checked from the path and edges on its left, given $U$. In particular we may expose this information without testing the right-hand edges below $U$ or the region below $h$.

\emph{A test at one scale.}
For $s=4h,16h,\ldots$ with $2s<H$, use coordinates relative to $(x,0)$ and take the union $P$ of the three rectangle graphs
\[
 [s,2s]\times[0,2s],\quad
 [-2s,2s]\times[s,2s],\quad
 [-2s,-s]\times[h,2s].
\]
They lie in $B$ and miss $U$. Under the free FK law on $P$, vertical crossings of the two legs and a horizontal crossing of the bridge occur together with probability at least $\epsilon>0$ uniformly. Indeed each rectangle marginal dominates its free law, and positive association gives the product bound. The crossings intersect in the overlap squares, giving a walk from the right bottom segment at height zero to the left leg at height $h$.

This walk must meet $p$. From the first hit of $h$ onward, replace excursions below $h$ by walks along the right leg at height $h$. These replacements avoid $p$. In the strip from $h$ to $H$ with horizontal buffers, the portion of $p$ from $(x,h)$ up to its first hit of $H$ separates the right and left bottom intervals. The modified walk joins them and so intersects this portion.

\emph{Which edges can be tested.}
Delete the vertices of $p$ from $P$ and take the vertices reachable from the right bottom segment by graph adjacency, ignoring all edge states. Let $F$ consist of all edges of $P$ incident to these reachable vertices, including edges into $p$. The walk just constructed up to its first hit of $p$ witnesses an actual connection using $F$.

All random edges in $F$ are unexamined. Indeed a walk to a reachable vertex at or above $h$ can be modified as before to start on the right interval at $h$ and stay above or on that row, avoiding $p$. This time use the \emph{full} augmented path to classify sides. The modified walk starts to its right and stays there, since it lies in the padded strip and misses the path and spokes. Edges leading from there into $p$ are on the same side. Edges outside $T$ and the omitted bottom horizontals were never queried.

Every omitted edge of $P$ can meet the graph of $F$ only at vertices of $p$. In the free comparison on $P$, conditioning on all omitted edges thus creates at most a wiring of those attachment vertices. In the square law they are all connected by the actual open $p$ outside $F$. Conditional on the exterior of $F$, the choice of $p$ imposes no further constraint and other wirings can only help. Any fixed perimeter edges in $F$ are open, also an improvement. Consequently the conditional law on $F$ dominates the free-$P$ marginal on $F$. The increasing event of an actual connection in $F$ from the side to $p$ has conditional probability at least $\epsilon$.

\emph{Summation.}
The graphs $P$ at successive scales are disjoint. The same comparison holds after testing earlier scales, so the probability of failure at all $k=\log_4(H/h)+O(1)$ scales for this label is at most $(1-\epsilon)^k$. Each success connects the crossing cluster containing the label to the side in $B$. We make the conditional estimate separately for each label given $U$, without exposing any other label's tests. Summing and averaging gives the bound $\E K\,(1-\epsilon)^k$, which implies \eqref{power}.
\end{proof}

\section{Two arms of a contour near a side}

Return to the free square. Scale by $\delta=1/N$ so its boundary is $\partial D$ for $D=(0,1)^2$. For each open cluster $C$, thicken its vertices and open edges by adding $[-\delta/4,\delta/4]^2$ to their union. Take the outer and all inner boundary loops of this set. Write $\Gamma_N$ for all the resulting contours and $\Gamma_N^\partial$ for the outer boundaries of clusters meeting $\partial D$. These are the conventions of \cite[\S2.4, pp.~12--13]{KSL}, taking the vertex boxes for $v\in C$ in the formula there. Taking all vertices for each cluster would already give disconnected sets when all edges are closed.

\subsection{The two banks and the boundary marks}

In lattice units draw the dual square with vertex coordinates $-1/2,1/2,\ldots,N+1/2$ and its perimeter open. Each other dual edge crosses a primal edge and is open exactly when that edge is closed. Contracting the perimeter and dropping its edges gives the planar dual multigraph, retaining parallel edges. For the complementary dual configuration $A^*$, its components correspond to the faces of the spanning subgraph with edges $A$. Thus Euler's formula gives
\[
 k(A^*)=1-|V|+|A|+k(A),\qquad |A^*|=|E|-|A|,
\]
where $V,E$ are the primal vertices and edges and the second count omits fixed edges. The ratio of the dual to primal weights is $q^{1-|V|+|E|/2}$. Hence the dual law is exactly the open-perimeter law of Theorem~\ref{contact}.

The local drawing describes which paths run alongside a contour. The diamond with diagonals a primal edge and its dual has a port at the midpoint of each side. For the horizontal edge from $(0,0)$ to $(1,0)$ the ports are $(1/4,\pm1/4)$ and $(3/4,\pm1/4)$. The boundary of the thickening pairs them horizontally for an open edge and vertically for a closed edge. Rotate for vertical edges. Each dual perimeter edge bounds an inward triangle with a primal vertex as apex. Its ports are paired by the exposed side of that vertex box, called a \emph{cap}. There are two such caps at a corner. These pairings give disjoint simple polygons, including the boxes of isolated vertices. They agree in order with the strand convention of \cite[\S\S2.1, 13.1 and 15]{OAI}, up to a change within each tile of size $O(\delta)$ in scaled coordinates.

At every port the incident primal and dual vertices are on opposite sides of the contour. For each color its successive vertices along a traversal coincide or are joined by an actual open edge, including along a cap. We call the two resulting walks the \emph{banks}. Neither walk crosses a contour. An outward normal ray from a cap midpoint immediately escapes the thickening, so the cap belongs to the outer boundary of its cluster. Conversely every boundary vertex supplies a cap. Thus a contour belongs to $\Gamma_N^\partial$ exactly when it uses a cap. No loop around the exterior of the dual perimeter is included.

\subsection{Prescribed points and near misses}

\begin{lemma}\label{point}
For fixed $z\in\partial D$ and $d>0$,
\[
 \lim_{r\downarrow0}\limsup_{N\to\infty}
 \Prob\bigl(\exists\,\gamma\in\Gamma_N:\ \diam\gamma\ge d,\
             \operatorname{dist}(z,\gamma)<r\bigr)=0.
\]
\end{lemma}
\begin{proof}
The primal bank would have a vertex within $r+O(\delta)$ of $z$ and be connected to distance at least $d/2-r-O(\delta)$. Center on a nearest dual wall vertex, using the dual corner for a corner. Along a straight side take the three rectangles of the preceding proof with both legs down to the dual wall. Their crossings now give a dual open path joining the wall on opposite sides of the center and separating the inner half-square of radius $s/2$ from the exterior of the half-square of radius $3s$. Indeed the legs stay to either side and their joining bridge stays above the inner square. At a corner use the two strips $[s,2s]\times[0,2s]$ and $[0,2s]\times[s,2s]$ in inward coordinates. Their crossings join the incident walls with the same separation in the quadrant. Such a barrier blocks the primal bank.

Take scales in mesh multiples, starting at $\lceil 8r/\delta\rceil\delta$ and increasing by factors of four up to a small fixed fraction of $d$ and of the clearance to the other corners. At each scale the free crossing lower bound and positive association give a uniformly positive chance of the barrier, conditional on the earlier disjoint tests. The number of tests tends to infinity in the indicated order of limits.
\end{proof}

Fix a compact interval $I$ in the interior of the bottom side and a small $\rho>0$ with $4\rho$ less than its distance to the corners. Let $E_N(r,\rho,I)$ mean that some contour has a point $w$ projecting onto $I$ at distance less than $r$ from the side, with two subarcs going in opposite directions from $w$ to distance $\rho$ from $w$, disjoint except at $w$, neither using a bottom cap. We exclude even a cap at $w$. The same definition applies on the other sides by symmetry.

\begin{theorem}[Two arms without contact]\label{arms}
For every such $I,\rho$,
\[
 \lim_{r\downarrow0}\limsup_{N\to\infty}\Prob(E_N(r,\rho,I))=0.
\]
This applies to a visit even if the contour uses a cap elsewhere.
\end{theorem}

\begin{proof}
Cover $I$ by finitely many intervals of length at most $\rho/4$, each inside a concentric window of width $\rho$ on the side. Keep these windows fixed. Use a physical height $u>0$ small compared with $\rho$, then $r<u/100$, then $\delta$ small compared with $r$. In the window containing the short interval for $w$, every contour point below height $4u$ is at distance less than $\rho$ from $w$, by the horizontal margin and the lower height bound $-\delta/4$. If either arm leaves the window sideways before reaching $4u$, a contour of diameter at least $\rho$ approaches one of the finitely many prescribed window endpoints to within $5u$. By Lemma~\ref{point} the upper limiting probability of this exception tends to zero as $u\downarrow0$.

Otherwise stop both arms at their first hits of a common horizontal level between $4u-2\delta$ and $4u$, chosen to avoid all vertices and horizontal segments. The resulting arc $\alpha$ through $w$ and the interval joining its endpoints on that line form a Jordan curve. Its bounded interior lies above the bottom dual wall, since the whole curve does. A path inside this region can escape below height $3u$ only through $\alpha$.

Take a port on $\alpha$ within $O(\delta)$ of $w$. The primal-dual segment through the port meets the curve just there and crosses it, since the two incident contour pieces enter opposite tiles. Exactly one of the two bank vertices is inside. Follow this bank towards one end of $\alpha$. Its actual open walk begins below $r+O(\delta)$ and stays inside up to height $2u+O(\delta)$, as it cannot cross a contour or yet reach the closing interval. It reaches that height because the arc rises nearly to $4u$.

More precisely, for each grid count rows from its own bottom, at physical height $0$ or $-\delta/2$. Take $H=\lfloor u/\delta\rfloor$ and $h=\lceil 2r/\delta\rceil$. From the last visit to row $h$ before the first hit of row $2H$ we obtain an actual crossing of $T$ on the inside color. For its horizontal range take the window enlarged by $\rho/8$ at both ends, rounded outward to that grid. This absorbs the bank displacement. Both the range and its $H$-buffer stay clear of the other sides. The aspect bounds for fixed $u,\rho$ are uniform in the mesh.

Apply Theorem~\ref{contact} to both grids and every window. If the inside crossing cluster connects to its bottom in $B$, the connection stays below the closing interval and hence inside the Jordan curve. For a dual endpoint this is impossible. From a primal endpoint draw the outward normal segment to the midpoint of the dual wall edge below it. This segment ends outside and intersects the contours only in the cap of that vertex. It must cross $\alpha$, forcing a bottom cap on the chosen arc.

Thus outside the endpoint exception the upper limiting probability is at most $C(u,\rho,I)(r/u)^c$ for fixed $u$. Send $r$ to zero and then $u$ to zero. This last limit gives no uniform power rate for the two-arm event.
\end{proof}

\section{A conditional application to marked loops}

For a loop, use a continuous map on the parameter circle $\R/\Z$ in the uniform closure of simple loops. Take the infimum of the uniform distance over circle homeomorphisms, allowing reversal, and identify representatives at zero distance. We remove constant pauses in positive-diameter limit loops. For collections with finitely many loops above each positive diameter, the matching distance is the infimum over partial bijections of the maximum of twice each matched loop distance and all unmatched diameters, on both sides. This normalization makes composition of partial matchings subadditive, since $|\operatorname{diam} f-\operatorname{diam} g|\le 2d(f,g)$ for loop distance $d$. Discard constants but retain indexed copies until multiplicity has been resolved. This uses the topology in \cite[\S2.3]{KSL} with the zero-distance convention of \cite[\S1.2]{OAI}. Euclidean and spherical distances are uniformly equivalent here.

\subsection{What a limit of the full ensemble determines}

\begin{lemma}\label{marks}
Suppose a subsequence of the full collections $\Gamma_N$ converges in distribution for this matching distance to a collection $\mathcal F$. Write $\mathcal F^\partial$ for its loops meeting $\partial D$. Along that subsequence,
\[
 (\Gamma_N\setminus\Gamma_N^\partial,\Gamma_N^\partial)
 \ \Longrightarrow\
 (\mathcal F\setminus\mathcal F^\partial,\mathcal F^\partial)
\]
in the product matching topology, retaining multiplicities.
\end{lemma}
\begin{proof}
Lemma~\ref{point} implies that almost surely no positive limit loop hits a given boundary point. Indeed use the open event with diameter strictly greater than $d$ and distance strictly less than $r$, then send $r$ to zero and $d$ down to zero. Apply this to the corners and a countable dense set on each side. No positive limit trace contains a nontrivial boundary arc. Since the traces lie in $\overline D$, the interior times of every pause-free positive loop are dense. Any open time interval on the boundary would be constant or cover a boundary arc.

Take deterministic diameter cutoffs descending to zero with no limiting diameter equal to a cutoff almost surely. At each cutoff there are finitely many matched positive loops, with tight counts. In an almost surely converging realization enumerate the limit loops above each cutoff, retaining earlier indices as the cutoff decreases. Matching gives a bijection above each fixed cutoff eventually, since the limit has a gap in diameters around it. Align the matched curves on the limit parameter circles so that convergence is uniform. One can use a countable dense family of circle homeomorphisms to approach the infimum in the loop distance.

Record the closed set of times each aligned discrete loop spends on caps. These sets lie in the compact space of nonempty closed subsets of the circle in Hausdorff distance with an isolated empty set adjoined. Thus the aligned curves, already converging, are jointly tight with their cap sets. Take a further joint limit including these sets, diagonally over cutoffs, and work on an almost surely converging realization of that limit. These realizations use the Skorokhod representation theorem for separable metric spaces. For the matching metric, finite collections from a countable dense family of curves are dense by truncation.

For a matched limit loop $f$, every limiting cap time maps to $\partial D$ by uniform convergence. If a boundary time $t$ is missing, an open interval about $t$ has closure disjoint from the limiting cap set. On both sides of $t$ within it choose times at which the loop differs from $f(t)$, using the absence of pauses. The contact lies away from the corners. Choose a rational trimmed side interval $I$ containing it in its relative interior and a rational $\rho$ admissible there and strictly smaller than both displacements.

For each fixed small $r$, the approximating loop eventually witnesses $E_N(r,\rho,I)$. Indeed its point at $t$ is within $r$ of the side, and its subarcs to first displacement $\rho$ in either direction stay in the interval free of caps and are disjoint except at their start by simplicity. For fixed side, $I$ and $\rho$, the probability of such a missing contact is bounded by the lower limit of these event probabilities along the extraction. Theorem~\ref{arms} makes it zero upon sending $r$ to zero. The witnesses are countable, so every limiting cap set is exactly $f^{-1}(\partial D)$ almost surely.

Isolation of the empty set gives the desired two submatchings at each cutoff. Unmatched small loops cost at most the cutoff in the limit. Every joint subsequential limit thus gives the stated law. The argument identifies the marks in distribution and requires no almost sure convergence of marks in a prescribed coupling.
\end{proof}

\subsection{A coupling for the three-state model}

Take $q=3$ and let $\Gamma$ be a nested conformal loop ensemble $\mathrm{CLE}_{24/5}$ in $D$, where $4\pi/\arccos(-\sqrt{3}/2)=24/5$. We specify the coupling needed to identify $\mathcal F$. To compare with the initial open wall of \cite[\S13.1]{OAI}, exchange primal and dual, translate the dual square and scale its $N+1$ steps to unit length. This changes positions by $O(\delta)$. A change of orientation is immaterial for the closed loops.

\paragraph{Coupling hypothesis.}
From every sequence $N\to\infty$ one can extract a further subsequence and a joint realization of the following data, with all properties holding simultaneously almost surely.
\begin{enumerate}
\item The full lattice loops converge in matching distance to an indexed collection $\mathcal F$ in $\overline D$, with distinct copies represented by distinct lattice loops. No point of $D$ has three visits in total among these limit loops, counting all copies and all visits after removal of pauses. At each interior trace point of each positive loop, every neighborhood contains two open disks off that trace on which the loop has absolute winding numbers zero and one respectively.
\item On the same space there is a collection $\Gamma$ of the specified nested law. Every nonconstant open traversal interval of every canonical loop in $\Gamma$ contains two visits to the same point of $D$.
\item A fixed countable dense set $Z\subset D$ misses all traces of both collections. For every $z\in Z$ the successive surrounding loops in the two collections have paired labels $(z,k)$, $k\ge1$, exhausting all copies of nonzero winding about $z$ in each. Every canonical loop occurs. The lattice-limit labels are the limits of the corresponding discrete surrounding loops, with equality indicators as indexed elements retained. Two labels give the same element in $\mathcal F$ if and only if they give the same element in $\Gamma$.
\item For each paired label the entire canonical traversal $g$ is contained in its lattice-limit partner $f$ in cyclic order within one turn, including any continuation of the exploration. Precisely, after orienting the loops there is a nondecreasing choice of representatives $s(t)$ on a dense set of canonical times lifted periodically to $\R$, with $s(t+1)=s(t)+1$ and $f(s(t))=g(t)$.
\end{enumerate}

These hypotheses isolate the fixed-square inputs from \cite[\S15, Lemmas~15.1--15.6 and Proposition~15.7]{OAI}. The cited OpenAI preprint is unrefereed. We do not rely on its identification argument and take the listed properties as assumptions. Finite-target driving data as in Proposition~14.4 alone do not give this coupling. Proposition~15.7 states traversal equality when one partner stays away from the wall, and Theorem~15.8 concerns the plane. Here the boundary visits themselves matter.

\begin{corollary}[Conditional marked square limit]\label{cle}
Under the coupling hypothesis, on the standard free square sequence at $q=3$,
\[
 (\Gamma_N\setminus\Gamma_N^\partial,\Gamma_N^\partial)
 \quad\Longrightarrow\quad
 (\Gamma\setminus\Gamma^\partial,\Gamma^\partial),
 \qquad
 \Gamma^\partial=\{g\in\Gamma:g\text{ meets }\partial D\}.
\]
This is the square sequence in \cite[Conjecture~2.8]{KSL}.
\end{corollary}
\begin{proof}
We extend the argument of \cite[pp.~100--101]{OAI} to pairs touching the wall. By the first paragraph of the proof of Lemma~\ref{marks}, every positive loop of $\mathcal F$ has an interior point. The winding-one disk there contains a target, so the labels exhaust these loops too. Equality of labels in both directions gives a bijection preserving the indicators of nonzero winding about every target.

For a matched pair $f,g$, an interior point of the trace of $f$ outside the trace of $g$ would have a ball of constant canonical winding. The two winding disks for $f$ in that ball each contain a target, a contradiction. Density of interior times and closedness of the trace of $g$ now give inclusion also at boundary times. Ordered containment gives the reverse inclusion.

It remains to identify traversals. The cyclic representative choice $s$ is strictly increasing, since equality at two parameters would make $g$ constant on the interval between them. Its generalized inverse
\[
 \pi(v)=\sup\{t:s(t)\le v\}
\]
is continuous, nondecreasing and of degree one. Indeed a jump would collapse an interval under $s$. At both ends of every fiber over $t$, taking one-sided limits of the dense representatives gives $f=g(t)$. Thus the only possible additions to the traversal are portions in nontrivial fibers, with both ends at the same anchor $g(t)$.

If such a portion varies, choose a varying compact subinterval inside it whose image is in $D$ and avoids the anchor, using density of interior times and absence of pauses. Each value there has a canonical preimage by trace equality. Two such preimages would lift to two different visits outside the fiber, violating the total visit bound together with the visit inside it. The unique canonical preimage varies continuously along the subinterval by compactness. Its image contains a nonempty open arc of canonical times, all of whose values have unique canonical visits, contrary to hypothesis~2. Hence only pauses can be inserted.

This identifies every matched pair as loops. Two indexed copies cannot coincide as traversals, since a canonical interior double visit would then give at least four visits in total. We may therefore pass to collections of distinct loops. Lemma~\ref{marks} identifies both subcollections, and every initial subsequence yields the same joint law.
\end{proof}


\begin{thebibliography}{9}
\bibitem{ASYZ}
M.~Ang, X.~Sun, P.~Yu and Z.~Zhuang.
Boundary touching probability and nested-path exponent for non-simple CLE.
\arxiv{2401.15904v3}.

\bibitem{DMT}
H.~Duminil-Copin, I.~Manolescu and V.~Tassion.
Planar random-cluster model: fractal properties of the critical phase.
\emph{Probab. Theory Related Fields} \textbf{181} (2021), 401--449.
\DOI{10.1007/s00440-021-01060-6}.
We use the numbering of \arxiv{2007.14707v2}.

\bibitem{KS}
A.~Kemppainen and S.~Smirnov.
Conformal invariance of boundary touching loops of FK Ising model.
\emph{Comm. Math. Phys.} \textbf{369} (2019), 49--98.
\DOI{10.1007/s00220-019-03437-0}.
\arxiv{1509.08858v3}.

\bibitem{KSL}
L.~Köhler-Schindler and M.~Lehmkuehler.
The fuzzy Potts model in the plane: scaling limits and arm exponents.
\emph{Probab. Theory Related Fields}.
\DOI{10.1007/s00440-024-01319-8}.
We use the numbering of \arxiv{2209.12529v2}.

\bibitem{OAI}
OpenAI.
Square-lattice FK interfaces and nested loops for $1\le q<4$.
\href{https://github.com/openai/math/blob/4eaee87/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{OpenAI Math Release preprint, September 23, 2026, commit 4eaee87}.
\end{thebibliography}
\end{document}